\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\PassOptionsToPackage{dvipsnames,svgnames,x11names}{xcolor}
\newcommand{\VideoLink}{https://arcg.is/r80vq2}
\newcommand{\VideoLinkShown}{arcg.is/r80vq2}  % the address as printed in Appendix A
\documentclass[
  11pt,
  a4paper]{article}
\usepackage{amsmath,amssymb}
\usepackage{setspace}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} % provide euro and other symbols
\else % if luatex or xetex
  \usepackage{unicode-math} % this also loads fontspec
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi
\usepackage{lmodern}
\ifPDFTeX\else
\fi
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{% use microtype if available
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} % disable protrusion for tt fonts
}{}
\makeatletter
\@ifundefined{KOMAClassName}{% if non-KOMA class
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{% else
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{% if KOMA class
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{xcolor}
\usepackage[margin=1in]{geometry}
\usepackage{longtable,booktabs,array}
\usepackage{calc} % for calculating minipage widths
\usepackage{etoolbox}
\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\IfFileExists{footnotehyper.sty}{\usepackage{footnotehyper}}{\usepackage{footnote}}
\makesavenoteenv{longtable}
\usepackage{graphicx}
\makeatletter
\def\maxwidth{\ifdim\Gin@nat@width>\linewidth\linewidth\else\Gin@nat@width\fi}
\def\maxheight{\ifdim\Gin@nat@height>\textheight\textheight\else\Gin@nat@height\fi}
\makeatother
\setkeys{Gin}{width=\maxwidth,height=\maxheight,keepaspectratio}
\makeatletter
\def\fps@figure{htbp}
\makeatother
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\usepackage{caption}
\usepackage{float}
\usepackage{titlesec}
\titleformat*{\section}{\Large\bfseries}
\titleformat*{\subsection}{\large\bfseries}
\titleformat*{\subsubsection}{\normalsize\bfseries}
\usepackage{fancyhdr}
\ifLuaTeX
  \usepackage{selnolig}  % disable illegal ligatures
\fi
\IfFileExists{bookmark.sty}{\usepackage{bookmark}}{\usepackage{hyperref}}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} % add URL line breaks if available
\hypersetup{
  pdftitle={Machine Dreams: The Early History and Mathematics of Computer Redistricting, 1950--1980},
  colorlinks=true,
  linkcolor={black},
  filecolor={Maroon},
  citecolor={Blue},
  urlcolor={blue!50!black},
  pdfcreator={LaTeX via pandoc}}

\title{Machine Dreams: The Early History and\\ Mathematics of Computer
Redistricting, 1950--1980}
\author{\textbf{John Hessler}\\
Applied Mathematician and Geographic Information Systems Scientist\\
Relic \{Code\} Lab\\
\href{mailto:jhessle1@jhu.edu}{\nolinkurl{jhessle1@jhu.edu}}}
\date{November 2026}

\ifPDFTeX
  \DeclareUnicodeCharacter{2212}{\ensuremath{-}}
  \DeclareUnicodeCharacter{00D7}{\ensuremath{\times}}
  \DeclareUnicodeCharacter{00B1}{\ensuremath{\pm}}
  \DeclareUnicodeCharacter{2264}{\ensuremath{\leq}}
  \DeclareUnicodeCharacter{2248}{\ensuremath{\approx}}
\fi
\begin{document}
\maketitle

\setstretch{1.15}
\vspace{0.5em}
\begin{flushright}
\begin{minipage}{0.74\textwidth}
\raggedright\itshape
``A computer may grind out district lines which can totally frustrate the popular will on an overwhelming number of critical issues.''
\par\vspace{0.5em}
\raggedleft\upshape\small --- Justice John M.\ Harlan II, dissenting,\\
\textit{Wells v.\ Rockefeller}, 394 U.S.\ 542 (1969)
\end{minipage}
\end{flushright}
\vspace{1em}

\hypertarget{abstract}{%
\subsection{Abstract}\label{abstract}}

Between 1961 and 1980, a small community of economists, operations
researchers, political scientists and engineers tried to turn
congressional and legislative districting into a problem a computer
could solve. This paper traces that effort from its 1950s preconditions
to the eve of the 1981 redistricting round. It reconstructs the
mathematics behind each major approach.

Three families of method emerged. The first was randomized or mechanical
growth procedures, following Vickrey (1961). The second was
location--allocation models that minimize a population ``moment of
inertia'', following Weaver and Hess (1963) and Hess et al.~(1965). The
third was local-search heuristics that trade units between districts,
following Nagel (1965). A fourth line, exact optimization by implicit
enumeration and set partitioning (Garfinkel and Nemhauser 1970), showed
what optimality would cost.

The paper argues that the project failed on its own terms but succeeded
in another sense. No state handed its map to a neutral algorithm. Yet
the work defined the vocabulary of modern districting: plans as
partitions of a graph, compactness as a measurable quantity, and
population equality as a hard numerical constraint. It also showed early
that the combinatorics of the problem defeat exhaustive search. By 1980
the computer had become a tabulation and evaluation tool in the hands of
map-drawers rather than a replacement for them. The paper opens and
closes by connecting that combinatorial barrier to current research.
There, NP-hardness results have pushed the field from searching for one
optimal map toward sampling large ensembles of valid plans.

\hypertarget{introduction}{%
\subsection{1. Introduction}\label{introduction}}

Redistricting is a partition problem. A state is cut into a fixed number
of districts, each a union of smaller geographic units such as counties,
census tracts, enumeration districts or precincts. Every possible map
reflects choices about which units belong together. For most of American
history, those choices were made by legislators with paper maps, colored
pencils and adding machines.

The idea that a machine could make those choices instead appeared in the
early 1960s, almost as soon as two conditions were met. First, the
Supreme Court made unequal district populations a constitutional
question, starting with \emph{Baker v. Carr} (1962). Second, digital
computers and the new discipline of operations research offered tools
for large assignment and allocation problems. The early advocates'
central claim was simple. If the rules were fixed in advance and a
computer applied them, there would be no room for gerrymandering.

This paper follows that claim from its roots in the 1950s to 1980. It
has two aims. The historical aim is to identify who built the first
redistricting algorithms, why, and with what result. The mathematical
aim is to state each method precisely enough that its strengths and
blind spots are visible. That includes its objective function, its
constraints and its search procedure.

The argument runs as follows. Section 2 describes the preconditions of
the 1950s. Section 3 covers the legal catalyst of 1962--1969. Section 4
sets out the formal model that all later work shares. Sections 5 to 8
examine the four main technical lines: Vickrey's procedural proposal,
the Weaver--Hess location--allocation model, Nagel's local search and
Garfinkel and Nemhauser's exact method. Section 9 surveys the 1970s.
Section 10 explains why fully automated districting had stalled by 1980,
and what computers were actually doing when the 1981 round began.

\begin{figure}
\centering
\includegraphics[width=0.92\textwidth,height=\textheight]{fig1.png}
\caption{\textbf{Figure 1.} Apart from Vickrey's 1961 proposal, the main
computer methods appeared in the decade after Baker v. Carr, as the
courts tightened the equality standard. Use in practice lagged until the
1970s, and even then it was limited.}
\end{figure}

\hypertarget{then-and-now-a-hard-problem}{%
\subsubsection{1.1 Then and now: a hard
problem}\label{then-and-now-a-hard-problem}}

The obstacle the pioneers kept running into now has a precise name.
Partitioning a graph into a fixed number of connected parts of equal
size is NP-complete, even for planar graphs
(\href{https://www.math.cmu.edu/~af1p/Texfiles/COMPLEXPART.pdf}{Dyer and
Frieze 1985}). Standard formulations of automated redistricting inherit
that hardness (Altman 1997). Exhaustive search therefore fails for a
structural reason, not only because the computers of the 1960s were
slow.

Current research responds in two ways. The first improves optimization.
Validi, Buchanan and Lykhovyd (2022) added exact contiguity constraints
to the Hess et al.~(1965) model, found that this did not make it harder
to solve, and computed optimally compact tract-level plans for 21
states. The second changes the question. Instead of searching for one
best map, researchers sample large ensembles of valid maps and ask
whether an enacted plan is an outlier among them (Chikina, Frieze and
Pegden 2017; Herschlag et al.~2020; McCartan and Imai 2023).

Moon Duchin and the MGGG Redistricting Lab have been central to this
second approach. Their Recombination (ReCom) Markov chain merges two
adjacent districts and splits them again along a random spanning tree.
It mixes far more efficiently than ``flip'' chains, which reassign one
unit at a time (DeFord, Duchin and Solomon 2021). Sampling has a
complexity barrier of its own: drawing connected partitions uniformly at
random is intractable in the worst case, even for the planar graphs that
arise in redistricting (Najt, DeFord and Solomon 2019). This paper
traces where these ideas began, and Section 11 returns to them.

\hypertarget{prelude-the-1950s}{%
\subsection{2. Prelude: the 1950s}\label{prelude-the-1950s}}

The secondary literature records no proposal for computer districting
before 1961. The 1950s matter because they supplied four of its
preconditions: a problem, a habit of measurement, the machines and the
mathematics.

\hypertarget{the-problem-malapportionment}{%
\subsubsection{2.1 The problem:
malapportionment}\label{the-problem-malapportionment}}

By mid-century many state legislatures had not redrawn their districts
in decades. Rural-to-urban migration had left wide population gaps.
Tennessee had not reapportioned its General Assembly since 1901. Moore
County, with 2,340 residents, sent two representatives, as did
Rutherford County with 25,316 (Steingart 2022). Congressional districts
within states also varied widely in size.

The federal courts declined to intervene. In \emph{Colegrove v. Green}
(1946), Justice Frankfurter warned courts away from the ``political
thicket'' of apportionment. Through the 1950s, malapportionment was a
political grievance without a legal remedy. No one needed an algorithm
to produce equal districts, because no court required them.

\hypertarget{the-habit-of-measurement}{%
\subsubsection{2.2 The habit of
measurement}\label{the-habit-of-measurement}}

Political scientists nonetheless began to quantify the problem. Dauer
and Kelsay (1955) ranked state legislatures by the smallest share of the
population that could, in principle, elect a majority of a chamber.
Indices like this turned ``unfairness'' into a number that could be
compared across states. That move set up the later idea that a district
plan could be scored.

Work on district shape also predates computers. In their 1963 review,
Weaver and Hess cite several pre-computer proposals for measuring
compactness. These include Kallenbach's ratio of east--west to
north--south extent, and a minimum-variance-of-population criterion
proposed by Pray and Maner and put to an unsuccessful referendum in
Oklahoma. Reock's (1961) circle-based measure appeared the same year as
Vickrey's paper.

One mathematical question had already been settled: apportionment among
the states. The method of equal proportions (Huntington--Hill) had been
fixed in federal law in 1941. It allocates seats as divisor-method
rounding, with no geography involved. Weaver and Hess later used the
same method to divide Delaware's 35 House seats among its three counties
(24, 5 and 6). Districting, by contrast, had no accepted method at all.

\hypertarget{the-machines}{%
\subsubsection{2.3 The machines}\label{the-machines}}

The Census Bureau took delivery of UNIVAC I in 1951. Over the decade,
digital computers proved themselves in data processing and scientific
calculation, though the market remained small (Steingart 2022). By the
early 1960s, large firms and universities had machines such as the IBM
7090. Nagel used one at Stanford in 1964--65. Census counts for small
units were becoming available on machine-readable media, which made
district-level tabulation practical.

\hypertarget{the-mathematics-operations-research}{%
\subsubsection{2.4 The mathematics: operations
research}\label{the-mathematics-operations-research}}

The most important inheritance was operations research. It grew out of
wartime logistics, and the Operations Research Society of America was
founded in 1952. Linear programming, the simplex method and the
transportation problem were standard industrial tools by the late 1950s.
The transportation problem is the problem of shipping goods from
warehouses to customers at least cost. Firms used it to assign customer
orders to depots.

The early computer districters were mostly practitioners of this
discipline. Many worked in industry with access to company computers
(Steingart 2022). Weaver and Hess came from Atlas Chemical Industries,
and their collaborators from DuPont, both in Wilmington, Delaware (Hess
et al.~1965). Their key insight was that districting resembles locating
warehouses and assigning customers to them. Related
``location--allocation'' models were being formalized in the same years
(Cooper 1963; Hakimi 1964). Lloyd's alternating centroid algorithm, now
called k-means, was circulating at Bell Labs from 1957, although it was
published only in 1982.

\hypertarget{the-legal-catalyst-19621969}{%
\subsection{3. The legal catalyst,
1962--1969}\label{the-legal-catalyst-19621969}}

Within seven years, the Supreme Court turned population equality from an
aspiration into a near-absolute numerical constraint. That shift created
both the demand for computer methods and the mathematical form they
took.

\begin{center}\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.0900}}>{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.2700}}>{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.6400}}@{}}
\toprule
Year & Case & Holding relevant to computation \\
\midrule
1962 & \emph{Baker v. Carr} & Malapportionment claims are justiciable;
no standard set \\
1963 & \emph{Gray v. Sanders} & Introduces the phrase ``one person, one
vote'' \\
1964 & \emph{Wesberry v. Sanders} & Congressional districts must be
equal ``as nearly as practicable'' \\
1964 & \emph{Reynolds v. Sims} & Both houses of state legislatures must
be substantially equal; mathematical exactness not required \\
1969 & \emph{Kirkpatrick v. Preisler} & Missouri congressional plan
(about 6\% total spread) struck; no de minimis deviation allowed \\
1969 & \emph{Wells v. Rockefeller} & New York plan struck; Harlan's
dissent warns that equality does not prevent gerrymandering \\
\bottomrule
\end{tabular}
\end{center}

\emph{Baker} opened the courthouse door without saying what a fair plan
was. \emph{Wesberry} and \emph{Reynolds} supplied the standard:
districts of equal population. For congressional districts, the
requirement tightened sharply in \emph{Kirkpatrick}. There the Court
required a good-faith effort to achieve precise equality and rejected
any fixed tolerance. By the end of the decade, congressional plans were
typically held to within about 1\%, and state legislative plans to about
10\% (Steingart 2022).

This legal history shaped the mathematics in three ways. First, equality
became a quantity a computer could check exactly, and a constraint an
optimizer could enforce. Second, tight tolerances forced map-drawers
onto smaller building blocks. Counties were too coarse, so plans had to
be assembled from census tracts, enumeration districts or precincts.
Smaller units mean many more units, and the number of possible plans
grows explosively with that number (Section 4).

Third, the decisions created a new institutional client. Courts that
struck down a plan often had to draw or choose a replacement. Weaver and
Hess (1963) wrote explicitly for judges who wanted a remedy that did not
require them to make political choices. Hess et al.~(1965) reported that
federal courts had received a computer plan for Delaware and had asked
for computer districts in Connecticut.

Justice Harlan saw the flaw early. Dissenting in \emph{Wells v.
Rockefeller}, he argued that strict equality was compatible with severe
gerrymandering. A computer, he noted, could generate many
equal-population plans with very different political effects (Steingart
2022). The rest of this paper can be read as a test of that observation.

\hypertarget{formalizing-the-districting-problem}{%
\subsection{4. Formalizing the districting
problem}\label{formalizing-the-districting-problem}}

All the methods in this paper share one underlying model, though no
single early author wrote it out in full. Stating it first makes the
differences between them clear.

\hypertarget{units-adjacency-and-plans}{%
\subsubsection{4.1 Units, adjacency and
plans}\label{units-adjacency-and-plans}}

Let the state consist of \(n\) indivisible units
\(V = \{1, \dots, n\}\). Each unit \(i\) has a population \(p_{i}\) and
a representative point \(x_{i}\), usually its geographic or population
center. Two units are adjacent if they share a boundary. Adjacency
defines a graph \(G = (V, E)\). Practitioners built this graph by hand
as a ``touch list'' of which units border which (Brace 2011). Let \(k\)
be the number of seats and \(\bar{P}\) the ideal district population:

\[
\bar{P} = \frac{1}{k}\sum_{i=1}^{n} p_i
\]

A districting plan is a partition of \(V\) into \(k\) nonempty sets
\(D_1, \dots, D_k\). Contiguity requires each \(D_{j}\) to induce a
connected subgraph of \(G\). Redistricting is therefore a problem of
partitioning a graph into connected parts.

\hypertarget{the-criteria}{%
\subsubsection{4.2 The criteria}\label{the-criteria}}

Population equality is usually written as a tolerance \(\tau\) around
the ideal:

\[
(1-\tau)\,\bar{P} \;\le\; P(D_j) = \sum_{i \in D_j} p_i \;\le\; (1+\tau)\,\bar{P}, \qquad j = 1,\dots,k
\]

It can also appear as an objective, such as minimizing the largest
deviation \(\max_j |P(D_j) - \bar{P}|\).

Compactness had no single definition. The early literature used at least
four families of measure:

\begin{itemize}
\tightlist
\item
  \textbf{Dispersion (moment of inertia).} Sum, over the district's
  population, of squared distances to the district's population center.
  This was the measure of Weaver and Hess (1963).
\item
  \textbf{Circumscribing circle.} District area divided by the area of
  the smallest enclosing circle (Reock 1961).
\item
  \textbf{Perimeter.} District perimeter compared with the circumference
  of a circle of equal area (Schwartzberg 1966).
\item
  \textbf{Diameter.} The squared distance between the two farthest
  units, divided by area. This is the test Garfinkel and Nemhauser
  (1970) used to screen candidate districts.
\end{itemize}

The dispersion measure is central to this history and deserves a
formula. With \(c_{j}\) the population-weighted center of district
\(j\):

\[
I(D_j) = \sum_{i \in D_j} p_i \,\lVert x_i - c_j \rVert^2, \qquad c_j = \frac{\sum_{i \in D_j} p_i x_i}{\sum_{i \in D_j} p_i}
\]

Other criteria could be added: following county or town lines, keeping
communities of interest together, or the partisan balance implied by
past vote counts. Most early work excluded partisan data on principle.
Nagel (1965) was the conspicuous exception.

\hypertarget{why-exhaustive-search-fails}{%
\subsubsection{4.3 Why exhaustive search
fails}\label{why-exhaustive-search-fails}}

The number of ways to partition \(n\) units into \(k\) nonempty groups
is the Stirling number of the second kind, \(S(n, k)\). When \(n\) is
much larger than \(k\), this is roughly \(k^n/k!\). The figures grow
very quickly:

\begin{longtable}[]{@{}lll@{}}
\toprule\noalign{}
Units (n) & Districts (k) & Partitions S(n, k) \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
30 & 6 & about \(3.0 \times 10^{20}\) \\
50 & 5 & about \(7.4 \times 10^{32}\) \\
100 & 10 & about \(2.8 \times 10^{93}\) \\
\end{longtable}

Contiguity and population limits rule out most of these partitions, but
the feasible remainder is still far too large to list for realistic
problems. A single state might have hundreds of tracts or thousands of
precincts. This is why every practical method in the period was a search
procedure that examined a tiny fraction of the plan space. Weaver and
Hess (1963) acknowledged that no known technique could produce a single
best answer. They expected better integer-programming solvers to arrive
within a few years.

That expectation did not account for computational complexity, a theory
still being formulated in the early 1970s (Karp 1972). Later analysis
showed that standard formulations of automated redistricting are
NP-hard. Exact solutions for large instances are therefore not expected
from faster computers alone (Altman 1997).

\hypertarget{three-formulations}{%
\subsubsection{4.4 Three formulations}\label{three-formulations}}

Early authors posed the problem in one of three ways:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Feasibility.} Find any plan that satisfies contiguity,
  population and compactness thresholds, by a procedure fixed in advance
  (Vickrey).
\item
  \textbf{Single-objective optimization.} Minimize one measure, such as
  total moment of inertia, subject to the population constraint (Weaver
  and Hess; Garfinkel and Nemhauser, who minimized population deviation
  subject to compactness).
\item
  \textbf{Weighted multi-criteria optimization.} Minimize a weighted sum
  of several penalties, with weights chosen by the user (Nagel).
\end{enumerate}

The choice of formulation is a choice of values. Choosing the objective,
the tolerance or the weights is already a political decision. That point
was made forcefully by critics of the period (Section 10).

\hypertarget{vickreys-procedural-proposal-1961}{%
\subsection{5. Vickrey's procedural proposal
(1961)}\label{vickreys-procedural-proposal-1961}}

The first call for automated districting came from an economist, not a
computer scientist. William Vickrey of Columbia University, a future
Nobel laureate, published ``On the Prevention of Gerrymandering'' in
\emph{Political Science Quarterly} in March 1961, a year before
\emph{Baker v. Carr}. Steingart (2022) identifies it as the first
proposal for automated redistricting. Vickrey described an algorithm in
principle but did not run one on a computer.

\hypertarget{the-argument-procedural-fairness}{%
\subsubsection{5.1 The argument: procedural
fairness}\label{the-argument-procedural-fairness}}

Vickrey's starting point was skeptical. He saw no agreed criterion of
substantive fairness by which a plan could be judged. He therefore
sought procedural fairness instead (Becker and Solomon 2020). The
districting process should be entirely mechanical, so that once it was
set up no human choice remained. The choice of procedure should also be
far enough removed from its results that no one could predict, in
detail, which plan it would produce. Gerrymandering requires foresight,
and Vickrey's idea was to remove the foresight.

The substantive requirements were minimal: equal population and
geographic compactness (Altman 1997). Vickrey judged that building such
a neutral procedure would be ``not at all difficult'' (Vickrey 1961,
110). That judgment proved too optimistic.

\hypertarget{the-mechanism-growing-districts}{%
\subsubsection{5.2 The mechanism: growing
districts}\label{the-mechanism-growing-districts}}

Later surveys classify Vickrey's procedure as an early ``flood fill''
method (Becker and Solomon 2020). In this type of algorithm, districts
grow outward from seed units:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Choose a starting unit by a rule fixed in advance, such as a random
  draw.
\item
  Add adjacent unassigned units, preferring those that keep the district
  compact, until the district reaches its population target.
\item
  Start the next district from an unassigned unit on the boundary of
  those already built.
\item
  If the remaining units cannot form a valid district, discard the
  attempt and restart.
\end{enumerate}

The output of such a procedure is a random variable: a draw from some
probability distribution over valid plans. That reframing is the
proposal's lasting contribution. It anticipates modern ensemble and
sampling methods, which judge a plan by comparing it with many neutrally
generated alternatives.

\hypertarget{limitations}{%
\subsubsection{5.3 Limitations}\label{limitations}}

The procedure has two limitations that later work made explicit. First,
it can get stuck. Growing districts one at a time can leave stranded
pockets of units that cannot be combined into a district of the right
size, so restarts are needed. Second, the distribution of plans it
produces is unknown and generally not uniform. The procedure is
``neutral'' only in the sense that no one chose the result. It is not
neutral in the sense of giving every valid plan an equal chance, so a
procedure chosen in advance can still systematically favor some kinds of
plan.

Vickrey's design was taken up directly in the Midwest. Thoreson and
Liittschwager (1967) built a computer simulation that grew districts by
attaching adjacent units, and Liittschwager (1973) later applied a
Vickrey-style method to Iowa (Altman 1997; Becker and Solomon 2020).

Figure 2 shows a frame from Animation 1, a reconstruction of this growth
procedure on a synthetic state. The animation includes a failed attempt
and the spread of outcomes across random starts (Appendix A).

\begin{figure}
\centering
\includegraphics[width=0.9\textwidth,height=\textheight]{anim1.jpg}
\caption{\textbf{Figure 2.} Still from Animation 1, Vickrey-style growth
on a synthetic state. The first attempt is stuck: the red cells are
walled in and cannot form a district of the right size.
\href{\VideoLink}{Watch the animations}.}
\end{figure}

\hypertarget{weaver-hess-and-crond-the-locationallocation-model}{%
\subsection{6. Weaver, Hess and CROND: the location--allocation
model}\label{weaver-hess-and-crond-the-locationallocation-model}}

The first working computer method came from Wilmington, Delaware, and it
was an application of industrial operations research. James B. Weaver
was an engineer at Atlas Chemical Industries and a member of Delaware's
civic Committee of 39. Sidney W. Hess was a recent operations research
PhD from Case who managed Atlas's operations research section (Steingart
2022). Their ``A Procedure for Nonpartisan Districting: Development of
Computer Techniques'' appeared in the \emph{Yale Law Journal} in 1963. A
fuller treatment, written with three DuPont operations researchers,
appeared in \emph{Operations Research} in 1965.

\hypertarget{compactness-as-moment-of-inertia}{%
\subsubsection{6.1 Compactness as moment of
inertia}\label{compactness-as-moment-of-inertia}}

Weaver and Hess defined the compactness of a plan as the sum, over its
districts, of each district's moment of inertia about its own population
center (Section 4.2). The plan with the smallest total is the most
compact. The measure is borrowed from mechanics. Each unit's population
acts like a mass, and the measure penalizes population that sits far
from the district's center.

The choice has two consequences. Because the measure weights by
population, it is not purely geometric. Districts tend to form around
concentrations of people, which the authors presented as a benefit for
communities of interest. And because distances are squared, elongated
districts are penalized heavily.

\hypertarget{the-integer-program}{%
\subsubsection{6.2 The integer program}\label{the-integer-program}}

In modern notation, the model of Hess et al.~(1965) chooses \(k\) units
as district centers and assigns every unit to one center. Let \(x_{ij}\)
= 1 if unit \(i\) is assigned to the district centered at unit \(j\),
and \(x_{jj}\) = 1 if unit \(j\) is a center. Let \(d_{ij}\) be the
distance between units \(i\) and \(j\), and let \(a < 1 < b\) be
population tolerances. Then:

\[
\begin{aligned}
\min \quad & \sum_{i=1}^{n}\sum_{j=1}^{n} d_{ij}^{2}\, p_i\, x_{ij} \\
\text{s.t.}\quad & \sum_{j=1}^{n} x_{ij} = 1 \quad \forall i \qquad \text{(each unit in one district)}\\
& \sum_{j=1}^{n} x_{jj} = k \qquad \text{(exactly } k \text{ centers)}\\
& a\,\bar{P}\,x_{jj} \le \sum_{i=1}^{n} p_i\, x_{ij} \le b\,\bar{P}\,x_{jj} \quad \forall j \qquad \text{(population)}\\
& x_{ij} \in \{0,1\}
\end{aligned}
\]

The population constraint also forces units to be assigned only to open
centers. Contiguity does not appear at all. Compact solutions tend to be
contiguous, but nothing guarantees it, and Weaver and Hess checked
contiguity by hand.

\hypertarget{the-warehouse-heuristic}{%
\subsubsection{6.3 The ``warehouse''
heuristic}\label{the-warehouse-heuristic}}

In 1963 no solver could handle this integer program at realistic scale.
Weaver and Hess therefore used a heuristic, which the 1965 paper
describes as a ``warehouse-location'' method. Units play the part of
customers, district centers the part of warehouses, and squared distance
times population the part of freight cost. The procedure alternates two
steps:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Choose trial centers} (initial guesses).
\item
  \textbf{Assign.} With the centers fixed, assign units to centers so as
  to minimize total moment of inertia, subject to exactly equal district
  populations. This is a transportation problem, which linear
  programming solves efficiently. The solution may split a few units
  between districts.
\item
  \textbf{Round.} Give each split unit wholly to the district that holds
  its largest share. This reintroduces a small population deviation.
\item
  \textbf{Re-center.} Compute each district's actual population center
  and its moment of inertia.
\item
  \textbf{Repeat} steps 2--4 with the new centers until assignments stop
  changing.
\item
  \textbf{Restart} from different initial guesses. Discard plans that
  are worse on both deviation and moment than another plan, then check
  the remaining plans for contiguity.
\end{enumerate}

The transportation step explains why only a few units are split. A basic
optimal solution of a transportation problem with \(n\) sources and
\(k\) destinations has at most \(n + k - 1\) positive entries. Every
unit needs at least one, so at most \(k - 1\) units can be divided.
Weaver and Hess cite the corresponding bound from Garvin's linear
programming textbook.

\hypertarget{a-balanced-k-means}{%
\subsubsection{6.4 A balanced k-means}\label{a-balanced-k-means}}

In later terminology, this procedure is a population-balanced version of
Lloyd's k-means algorithm. With centers fixed, the assignment step is
optimal. With assignments fixed, the population centroid minimizes the
sum of weighted squared distances. Before rounding, then, each iteration
cannot increase the objective. The method converges, but to a local
optimum that depends on the starting centers. The rounding step can also
break this monotone improvement. Hence the authors' reliance on many
restarts, and their admission that results depend on the initial
guesses.

\hypertarget{the-sussex-county-test}{%
\subsubsection{6.5 The Sussex County
test}\label{the-sussex-county-test}}

Weaver and Hess tested the method on Sussex County, Delaware, not the
whole state. In 1960 the county had 73,195 residents and six House
seats, an ideal of 12,199 per district. The building blocks were census
enumeration districts averaging about 700 people, ranging from 0 to
2,200. The authors examined about 20 sets of starting centers. The first
trial gave a maximum deviation of 5\% and a moment of 143,774 (in map
units). After re-centering, the best plan reached 1\% deviation and a
moment of 133,923, about 7\% lower. Further iterations produced little
or no change.

\hypertarget{crond-and-the-gerry-index}{%
\subsubsection{6.6 CROND and the Gerry
Index}\label{crond-and-the-gerry-index}}

To put the method into practice, Weaver, Hess and DuPont colleagues
founded Computer Research on Nonpartisan Redistricting, Inc.~(CROND). It
received a \$96,000 Ford Foundation grant through the National Municipal
League. CROND drew maps for Delaware's legislature and consulted with
Pennsylvania, New York and Nevada (Steingart 2022). Hess et al.~(1965)
reported that federal courts had received a computer plan for Delaware
and asked for computer districts in Connecticut.

The CROND network also produced an early interactive system. Chandler
Harrison Stevens, an MIT economist and independent member of the
Massachusetts House from 1965 to 1968, built GEODATA in 1966. It was a
``man-machine'' display system that let users move towns between
districts on a screen. Stevens renamed the moment-of-inertia measure the
``Gerry Index''. He used it to show that the Massachusetts legislative
committee's congressional plan was the least compact of the
alternatives. His results also showed that plans within 1\% population
deviation could still differ widely in compactness. In other words, room
for traditional gerrymandering remained even under strict equality
(Steingart 2022).

Stevens himself called districting an art as well as a science. Weaver
later conceded that the CROND technique worked by trial and error
(Altman 1997). He also said the parties later turned computers to
gerrymandering (Steingart 2022).

Figure 3 shows a frame from Animation 2, which steps through the assign,
round and re-centre cycle on a synthetic state. The animation includes a
contiguity failure and a restart that converges to a different plan
(Appendix A).

\begin{figure}
\centering
\includegraphics[width=0.9\textwidth,height=\textheight]{anim2.jpg}
\caption{\textbf{Figure 3.} Still from Animation 2, the Weaver--Hess
model. In the transportation step, two-coloured cells are units split
between districts; there are at most $k - 1 = 5$.
\href{\VideoLink}{Watch the animations}.}
\end{figure}

\hypertarget{nagels-local-search-and-the-other-1960s-programs}{%
\subsection{7. Nagel's local search and the other 1960s
programs}\label{nagels-local-search-and-the-other-1960s-programs}}

The second major method treated districting as improvement rather than
construction. It started from an existing map and changed it one step at
a time. Its author, the political scientist Stuart S. Nagel, was also
the first to say openly that a program could serve partisan goals.

\hypertarget{simplified-bipartisan-computer-redistricting}{%
\subsubsection{7.1 ``Simplified Bipartisan Computer
Redistricting''}\label{simplified-bipartisan-computer-redistricting}}

Nagel earned his PhD at Northwestern in 1961 and taught at the
University of Illinois. As a fellow at Stanford's Center for Advanced
Study in the Behavioral Sciences in 1964--65, he programmed an IBM 7090.
The result appeared in the \emph{Stanford Law Review} in 1965 (Steingart
2022). His program let the user weight three considerations: population
equality among districts, contiguity and compactness, and the effect of
the plan on the partisan balance of power (ICPSR 7244). Partisan effects
were estimated from past voting returns.

The search worked on a starting plan, usually the existing map, using
two kinds of change:

\begin{itemize}
\tightlist
\item
  \textbf{Move:} shift one unit from its district to an adjacent
  district.
\item
  \textbf{Trade:} swap two units on either side of a shared boundary. A
  trade can improve compactness while leaving populations nearly
  unchanged (Becker and Solomon 2020).
\end{itemize}

A change was kept if it improved the weighted score, and the program
stopped when no single move or trade helped.

\hypertarget{the-mathematics-of-local-search}{%
\subsubsection{7.2 The mathematics of local
search}\label{the-mathematics-of-local-search}}

In formal terms, Nagel's method is descent on a weighted objective. For
a plan \(\pi\) = (\(D_1, \dots, D_k\)):

\[
F(\pi) = w_1\,\Delta(\pi) + w_2\,C(\pi) + w_3\,B(\pi)
\]

Here \(\Delta\) is a population-deviation penalty, \(C\) a compactness
penalty and \(B\) a partisan term, which can reward either balance or
advantage. The neighborhood of a plan is the set of contiguous plans
reachable by one move or one trade. The algorithm replaces the current
plan with an improving neighbor until none exists.

Three properties follow. First, the result is a local optimum only, and
Nagel acknowledged that his algorithm did not guarantee the lowest
possible score. He argued that it would be low enough to satisfy
political and judicial authorities (Becker and Solomon 2020). Second,
the result depends heavily on the starting plan. Starting from the
existing map tends to produce plans close to it, which quietly protects
incumbents. Third, the weights \(w\) are the user's choice, and so is
the sign of the partisan term. The same program could produce a
bipartisan plan or a gerrymander.

Nagel was candid about this. He criticized Forrest's claim that
computers could not gerrymander. He also released his program freely,
while Forrest kept his proprietary (Steingart 2022). The program was
later archived at ICPSR.

\hypertarget{nagels-program-in-practice}{%
\subsubsection{7.3 Nagel's program in
practice}\label{nagels-program-in-practice}}

The local-search approach had the longest practical life of any 1960s
method. In Illinois, Nagel's program was tested but did not move the
legislature. Deadlock there led to an at-large election. In California
in November 1965, William Below, a staff analyst for the Assembly
Committee on Elections and Reapportionment, adapted Nagel's program.
Below described it as preserving the political status quo and avoided
questions about its criteria (Steingart 2022).

The code also outlived the decade. Jack Moshman of Moshman Associates
maintained a COBOL program derived from Nagel's work. In the late 1970s,
a team including Kimball Brace used it on Massachusetts's 359 towns. The
state was expected to lose a congressional seat after the 1980 census.
Nearly 100 runs with varied criteria all pointed to the same district
for elimination. The legislature eliminated a different one (Brace
2011). Brace recalls that the program tended to produce snake-like
districts. It was more useful for testing human-drawn plans and
producing reports than for drawing maps.

\hypertarget{forrest-harris-and-kaiser-the-neutrality-claim}{%
\subsubsection{7.4 Forrest, Harris and Kaiser: the neutrality
claim}\label{forrest-harris-and-kaiser-the-neutrality-claim}}

Other 1960s authors made stronger claims for neutrality. Edward Forrest,
of the early software firm Computer Applications, Inc., published
``Apportionment by Computer'' in \emph{The American Behavioral
Scientist} in 1964. He argued that a computer does not know how to
gerrymander, so its maps would be unbiased (Becker and Solomon 2020).
His program's details were never published. New York's advisory council
on reapportionment hired him in 1965 and concluded that human judgment
still did better on some problems (Steingart 2022).

Harris (1964) and Kaiser (1966) argued, in \emph{Behavioral Science} and
the \emph{Midwest Journal of Political Science} respectively, that
gerrymandering could be eliminated by requiring maximally compact
districts (Altman 1997). Their ``objective'' methods rested on the same
assumption as Weaver and Hess: that one geometric criterion could stand
in for fairness.

\hypertarget{iowa-from-simulation-to-statute}{%
\subsubsection{7.5 Iowa: from simulation to
statute}\label{iowa-from-simulation-to-statute}}

The most durable institutional use began in Iowa. John Liittschwager of
the University of Iowa College of Engineering and his students developed
a sequence of programs. Thoreson and Liittschwager (1967) described
districting by computer simulation, growing districts from adjacent
units. Gearhart and Liittschwager (1969) described a fuller system,
including supporting programs for the entire redistricting process,
developed through Iowa subdistricting work. Liittschwager (1973)
summarized it as the Iowa Redistricting System.

These programs were tied to the university's computer center. A 1981
memo from the Iowa Legislative Service Bureau notes that the Bureau
planned to use the Iowa Redistricting System again. Because the programs
could be run only in Iowa City, staff spent considerable time driving
there from Des Moines (Iowa Legislative Service Bureau 1981). Iowa's
nonpartisan, staff-drawn process remains the clearest case of
computational districting surviving into practice.

\hypertarget{beyond-the-united-states}{%
\subsubsection{7.6 Beyond the United
States}\label{beyond-the-united-states}}

The problem also attracted operations researchers abroad. Mills (1967)
addressed local government electoral boundaries in Britain in the
\emph{Operational Research Quarterly}. British geographers later
produced the most thorough spatial analysis of the period (Gudgin and
Taylor 1979).

Figure 4 shows a frame from Animation 3, which runs this move-and-trade
search on a synthetic state and then reruns it with only the partisan
weight changed (Appendix A).

\begin{figure}
\centering
\includegraphics[width=0.9\textwidth,height=\textheight]{anim3.jpg}
\caption{\textbf{Figure 4.} Still from Animation 3, Nagel-style local
search. With the same program, starting map and votes, changing one
weight gives Party A 3, 4 or 2 of 6 seats.
\href{\VideoLink}{Watch the animations}.}
\end{figure}

\hypertarget{exact-optimization-garfinkel-and-nemhauser-1970}{%
\subsection{8. Exact optimization: Garfinkel and Nemhauser
(1970)}\label{exact-optimization-garfinkel-and-nemhauser-1970}}

By 1970, integer programming had advanced enough for two operations
researchers to try what Weaver and Hess had called premature: finding
provably optimal plans. Robert S. Garfinkel of the University of
Rochester and George L. Nemhauser, then of Cornell and the Center for
Operations Research and Econometrics in Louvain, published ``Optimal
Political Districting by Implicit Enumeration Techniques'' in
\emph{Management Science} in April 1970. Their algorithm finds all
optimal solutions for a given set of criteria.

\hypertarget{two-phases}{%
\subsubsection{8.1 Two phases}\label{two-phases}}

The method separates the problem into generation and selection.

\textbf{Phase 1: enumerate feasible districts.} Treat units as
indivisible. Generate every subset of units that could serve as a
district, meaning it is contiguous, compact and within the allowed
population deviation. Compactness was imposed as a screening test based
on the district's diameter (the distance between its two farthest units)
relative to its area. The enumeration is implicit. A tree search builds
districts unit by unit and prunes any branch that can no longer satisfy
the tests, so most candidates are never examined.

\textbf{Phase 2: select a partition.} Choose exactly \(M\) of the
feasible districts so that every unit is covered exactly once. Among
those choices, minimize the largest deviation of any district's
population from the mean.

\hypertarget{the-set-partitioning-formulation}{%
\subsubsection{8.2 The set-partitioning
formulation}\label{the-set-partitioning-formulation}}

Let \(J\) index the feasible districts from Phase 1, with \(a_{ij}\) = 1
if unit \(i\) belongs to district \(j\). Let \(P_{j}\) be its population
and \(\delta_j = |P_j - \bar{P}|\) its deviation. With binary \(y_{j}\)
= 1 if district \(j\) is selected:

\[
\begin{aligned}
\min \quad & z \\
\text{s.t.}\quad & \sum_{j \in J} a_{ij}\, y_j = 1 \quad \forall i \qquad \text{(each unit covered exactly once)}\\
& \sum_{j \in J} y_j = M \\
& z \ge \delta_j\, y_j \quad \forall j \in J \\
& y_j \in \{0,1\}
\end{aligned}
\]

This is a set-partitioning problem with a bottleneck (min--max)
objective. Garfinkel and Nemhauser solved it by a second implicit
enumeration over the columns, which yields every optimal plan, not just
one.

\hypertarget{what-the-method-showed}{%
\subsubsection{8.3 What the method
showed}\label{what-the-method-showed}}

The paper was a mathematical success and a practical warning. Its
two-phase design reversed the roles of the criteria relative to Weaver
and Hess. Compactness became a constraint and population equality the
objective, which matches the legal priority set by \emph{Kirkpatrick}.
It also made contiguity exact, which the warehouse heuristic never did.

The cost was scale. The number of feasible districts in Phase 1 grows
exponentially with the number of units, and Phase 2 is itself a hard
combinatorial problem. Exact methods of this period could be applied
only to very small instances (Altman 1997). Real states with hundreds or
thousands of building blocks were out of reach.

The structure nonetheless proved durable. Generating candidate districts
and then choosing a partition of them is the template for later
column-generation methods for districting, including the work of
Mehrotra, Johnson and Nemhauser (1998). Other enumeration approaches
followed in the 1970s and early 1980s, such as Shepherd and Jenkins's
enumeration of ``amalgamations'', Papayanopoulos (1973), and Rossiter
and Johnston's program GROUP (1981). All of them ran into the same
combinatorial wall.

Figure 5 shows a frame from Animation 4, which runs both phases of the
method on a 5 × 5 grid and compares how the number of possible plans
grows with problem size (Appendix A).

\begin{figure}
\centering
\includegraphics[width=0.9\textwidth,height=\textheight]{anim4.jpg}
\caption{\textbf{Figure 5.} Still from Animation 4, the
Garfinkel--Nemhauser method: the provably optimal plan for the 5 × 5 toy
instance. \href{\VideoLink}{Watch the animations}.}
\end{figure}

\hypertarget{the-1970s-refinement-measurement-and-limited-practice}{%
\subsection{9. The 1970s: refinement, measurement and limited
practice}\label{the-1970s-refinement-measurement-and-limited-practice}}

The 1970s produced few new paradigms. They brought refinements of the
1960s methods, a large literature on measuring districts, and the first
routine but limited use of computers by legislatures.

\hypertarget{the-1971-round}{%
\subsubsection{9.1 The 1971 round}\label{the-1971-round}}

Computer methods met real practice for the first time after the 1970
census. Software capable of automated redistricting was deployed in a
limited way in at least three state legislatures in 1971. Because
automation proved elusive, these systems were generally used only to
tabulate data (Altman, Mac Donald and McDonald 2005). Most states still
worked with paper maps and adding machines, and districts tended to
follow counties and townships (Brace 2011).

The idea still had public appeal. On November 17, 1970, the
\emph{St.~Louis Post-Dispatch} urged that Missouri's redistricting be
done by computer rather than by partisan bargaining. Students at
Washington University in St.~Louis took up the challenge (Helbig, Orr
and Roediger 1972). Their paper in \emph{Communications of the ACM}
considered only nonpartisan criteria: population equality, compactness,
contiguity and preservation of natural or political boundaries. Using
1970 census data, they reported plans for Missouri's ten congressional
districts and the seven St.~Louis County Council seats. They stressed
that computer redistricting involved much more than simply feeding
population figures into a machine.

\hypertarget{new-algorithms}{%
\subsubsection{9.2 New algorithms}\label{new-algorithms}}

Much of the decade's technical work appeared in a 1973 volume of the
\emph{Annals of the New York Academy of Sciences} on quantitative
methods for representation and apportionment, edited by Papayanopoulos.
The methods covered most of the design space later surveys recognize
(Altman 1997):

\begin{itemize}
\tightlist
\item
  \textbf{Block-trading hill climbing} (Moshman and Kokiko 1973),
  extending Nagel's move-and-trade search.
\item
  \textbf{Clustering} (Bodin 1973), which builds districts by adding
  tracts iteratively.
\item
  \textbf{Vickrey-style growth applied to Iowa} (Liittschwager 1973).
\item
  \textbf{Cartographic transformation} (Tobler 1973), which remaps a
  state so that area is proportional to population. Districting the
  distorted map with simple geometric rules then yields equal-population
  districts.
\item
  \textbf{Enumeration and review} (Papayanopoulos 1973).
\end{itemize}

The Rose Institute at Claremont described a tract-adding method in 1980
(Altman 1997).

\hypertarget{measuring-compactness}{%
\subsubsection{9.3 Measuring compactness}\label{measuring-compactness}}

As automatic drawing stalled, attention shifted to measuring plans drawn
by people. Compactness measures multiplied. Reock (1961) compared a
district's area with its smallest enclosing circle. Schwartzberg (1966)
compared perimeters. Taylor (1973) proposed a shape measure in the
\emph{American Political Science Review} based on the indentations of a
district's boundary. Each captures a different aspect of irregularity,
and no consensus emerged. This was a quiet blow to the 1960s project. If
experts could not agree on what compactness meant, maximizing ``the''
compactness could not settle disputes.

\hypertarget{geography-and-partisan-outcomes}{%
\subsubsection{9.4 Geography and partisan
outcomes}\label{geography-and-partisan-outcomes}}

The most important conceptual advance of the decade came from British
geographers. In \emph{Seats, Votes, and the Spatial Organisation of
Elections}, Gudgin and Taylor (1979) framed districting explicitly as a
set-partitioning problem (Altman 1997). They studied how the division of
space into districts shapes how votes turn into seats. Their analysis
showed that the seat outcome depends on the districting even when every
plan obeys the same neutral rules. Districting has partisan consequences
whether or not anyone intends them. This confirmed Harlan's intuition
with spatial analysis. It also pointed toward the later practice of
judging a plan against a set of alternatives.

\hypertarget{the-legal-backdrop}{%
\subsubsection{9.5 The legal backdrop}\label{the-legal-backdrop}}

The Supreme Court relaxed equality for state legislatures in the 1970s.
In cases such as \emph{Mahan v. Howell} and \emph{Gaffney v. Cummings}
(both 1973), it allowed modest deviations, leading to a rule of thumb of
about 10\%. For congressional districts, the strict \emph{Kirkpatrick}
standard held. The Court reaffirmed it in \emph{Karcher v. Daggett}
(1983), which struck down a New Jersey plan with a total deviation of
under 1\%. Congressional districting thus remained the domain in which
precise arithmetic mattered most, and the one in which computer
tabulation was most valuable.

One statutory change mattered for computing. Public Law 94-171 (1975)
set up a voluntary program under which states could supply their own
geography, such as precincts, to the Census Bureau for tabulation (Brace
2011). This prepared the way for the 1980 redistricting data.

\hypertarget{why-automated-districting-stalled-and-the-landscape-in-1980}{%
\subsection{10. Why automated districting stalled, and the landscape in
1980}\label{why-automated-districting-stalled-and-the-landscape-in-1980}}

By 1980, no state had handed its districting to a neutral algorithm.
Iowa came closest, with nonpartisan staff working with university-built
software. The four approaches had complementary strengths and a shared
set of weaknesses.

\begin{center}\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.1667}}>{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.1667}}>{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.1667}}>{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.1667}}>{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.1667}}>{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.1667}}@{}}
\toprule
Approach & Key work & Objective & Contiguity & Optimality & Main weakness \\
\midrule
Procedural growth & Vickrey 1961; Thoreson and Liittschwager 1967 &
None; feasibility by a fixed rule & Built in & None claimed & Can get
stuck; unknown distribution over plans \\
Location--allocation & Weaver and Hess 1963; Hess et al.~1965 & Minimize
total moment of inertia & Not enforced; checked by hand & Local optimum;
depends on seeds & Splits units; compactness stands in for fairness \\
Local search & Nagel 1965; Moshman and Kokiko 1973 & Weighted sum of
population, compactness, partisan terms & Enforced by moves & Local
optimum; depends on starting plan & Weights are political choices;
snake-like districts \\
Exact enumeration & Garfinkel and Nemhauser 1970 & Minimize maximum
population deviation & Exact & Global, all optima & Only very small
instances \\
\bottomrule
\end{tabular}
\end{center}

\hypertarget{five-reasons}{%
\subsubsection{10.1 Five reasons}\label{five-reasons}}

\textbf{1. Combinatorics.} The plan space is astronomically large
(Section 4.3). Exact methods worked only on toy problems. Heuristics
returned local optima that depended on arbitrary starting points. Every
method that reached real scale was, as Weaver admitted of CROND's, a
form of trial and error.

\textbf{2. The criteria are values.} Each method needed an objective, a
tolerance or a set of weights. Critics argued from the start that these
choices embed political values (Dixon 1968; Altman 1997). Alfred de
Grazia (1963) went further. He attacked the equal-population doctrine
itself as a ``number obsession'' that treated citizens as
interchangeable. To make the point, he sketched an algorithm that could
generate millions of maps, and argued that choosing among them exposed
the problem (Steingart 2022). The proliferation of compactness measures
(Section 9.3) showed that even the most ``technical'' criterion had no
agreed definition.

\textbf{3. Many acceptable plans.} Every method produced a set of
acceptable plans, not a single answer. Weaver and Hess conceded that
some discretion might be needed to choose among them (Steingart 2022).
Stevens showed that plans within 1\% of equality could differ widely in
shape. Gudgin and Taylor showed that they could differ in partisan
outcome. Choosing from the set put politics back into the process, as
Harlan had predicted.

\textbf{4. Institutions.} Legislators had little reason to give up
control of their own districts. Illinois deadlocked despite Nagel's
program, and New York's advisory council concluded that human judgment
still beat the machine on some problems. California's staff used Nagel's
code to preserve the status quo. In Massachusetts, a hundred computer
runs did not decide which seat the legislature cut (Steingart 2022;
Brace 2011). Even Ronald Reagan, as governor of California, publicly
endorsed computer redistricting with political registration excluded
(Goff 1972, quoted in Altman 1997). Endorsements like his did not
translate into delegation.

\textbf{5. Data and infrastructure.} There were no digital maps.
Adjacency ``touch lists'' were compiled by hand, and work ran on
mainframes using punch cards and keypunch sheets. Personal computers did
not arrive until about 1983--84, and geographic information systems were
in their infancy (Brace 2011). Redistricting software cost
\$60,000--75,000 in 1980 (Brace 2011).

\hypertarget{the-computer-in-1980}{%
\subsubsection{10.2 The computer in 1980}\label{the-computer-in-1980}}

What computers actually did on the eve of the 1981 round was tabulate.
By 1981 only a handful of states used redistricting computer systems,
mainly to tabulate population and race by district (Altman, Mac Donald
and McDonald 2005).

The 1980 census made that tabulation newly feasible. Under Public Law
94-171, the Census Bureau asked states to freeze precinct boundaries by
April 1977. Fifteen states used the program's first option and 29 an
alternative approach. Five contracted for statewide block data: Georgia,
Mississippi, New York, Rhode Island and Virginia. Six did not take part:
Colorado, Hawaii, Massachusetts, New Mexico, Vermont and Wyoming. The
redistricting file was released in February and March 1981, with total
population and racial breakdowns but no voting-age population. That came
later in 1981 (Brace 2011).

The work was physical. In Illinois, a consulting team for the House
minority leader matched about 11,000 precincts to roughly 100,000 census
blocks on punch cards. Students spent the summer of 1980 tracing
precincts onto 3-by-4-foot census maps. Computer time came from a
Springfield bank, usually after 9 p.m., and printouts came back by 4--5
a.m. (Brace 2011). In Michigan, the same firm combined census data with
election returns for the Democratic Party.

These tools served map-drawers who had political goals. Steingart (2022)
draws the period's irony. Computers made strict numerical equality the
central criterion, and equality checked by computer shielded legislators
from challenges on other grounds. It also gave them more room to shape
districts within the law. A technology first promoted as an antidote to
gerrymandering was, by 1981, becoming one of its instruments. The full
shift came after this paper's endpoint. Personal computers and GIS
spread in the mid-1980s, TIGER files arrived in 1990, and by 1991 almost
every state used computers to redistrict (Altman, Mac Donald and
McDonald 2005).

\hypertarget{conclusion}{%
\subsection{11. Conclusion}\label{conclusion}}

The first two decades of computer redistricting failed to deliver what
their advocates promised: a neutral machine that would make
gerrymandering impossible. Yet they built almost all of the intellectual
equipment the field still uses.

Four legacies stand out. First, the formal model: a plan as a partition
of a weighted adjacency graph into connected parts, with population
equality as a tolerance constraint. Second, Weaver and Hess's moment of
inertia, whose balanced k-means logic survives in modern centroid and
power-diagram methods. Third, Vickrey's procedural idea, that a fixed
random process yields a distribution over plans. It resurfaced decades
later in ensemble and Markov chain methods for evaluating maps. Fourth,
Garfinkel and Nemhauser's generate-then-select structure, the ancestor
of column-generation approaches.

The period's deepest lesson was negative, and its pioneers learned it
quickly. An algorithm can enforce criteria but cannot choose them.
Choosing an objective, a tolerance, a compactness measure, a set of
weights or even a starting map is a political act. Because the plan
space is vast, any tractable method returns one of many acceptable plans
for reasons that are partly arbitrary. Harlan's 1969 warning, Stevens's
compactness results and Gudgin and Taylor's spatial analysis all point
to the same conclusion. Population equality, the one criterion the
computer could enforce perfectly, left most of the politically relevant
freedom intact.

The complexity barrier those pioneers met has not been broken. It has
been worked around. Each modern line of research has an ancestor in this
period. Exact integer programs that now enforce contiguity at the scale
of whole states extend the Hess et al.~model (Validi, Buchanan and
Lykhovyd 2022). Generate-then-select column generation descends from
Garfinkel and Nemhauser (Mehrotra, Johnson and Nemhauser 1998).
Single-unit ``flip'' chains are random versions of Nagel's moves.
Recombination and sequential Monte Carlo samplers are disciplined
descendants of Vickrey's growth procedure (DeFord, Duchin and Solomon
2021; McCartan and Imai 2023).

What changed is the computer's role. In the 1960s it was offered as the
author of a neutral map. Today it more often supplies the baseline: a
large set of lawful alternatives against which a human-drawn map is
judged. Ensemble analyses have been used as evidence in redistricting
litigation (Herschlag et al.~2020). In \emph{Allen v. Milligan} (2023),
the Supreme Court affirmed a ruling in which illustrative plans drawn by
Duchin for the plaintiffs had been found to perform generally better on
compactness, on average, than the state's plan. Sampling is itself
provably hard in the worst case (Najt, DeFord and Solomon 2019), so
these methods trade proofs of optimality for statistical evidence. That
trade began with Vickrey.

By 1980, the computer had settled into the role it would hold through
the next decade, as a tabulating and evaluating assistant to people with
interests. The ambition of the 1960s did not disappear. It waited for
the cheap computing, digital geography and statistical frameworks that
made it possible, after 2000, to ask a different question. Not ``what is
the fair map?'' but ``how unusual is this map among all the maps that
could have been drawn?'' The tool for answering it, a neutral random
process that generates plans, was first sketched by Vickrey in 1961.

\hypertarget{appendix-a.-supplementary-animations}{%
\subsection{Appendix A. Supplementary
animations}\label{appendix-a.-supplementary-animations}}

Four animations accompany this paper. Each runs a working reconstruction
of one method on a synthetic test case, with on-screen commentary. They
show how the methods behave. They are not historical maps, and the code
is not the original authors' code. All videos are 1080p MP4. Stills appear
as Figures 2--5, and all four videos are available here: \href{\VideoLink}{Watch the animations} (\href{\VideoLink}{\texttt{\VideoLinkShown}}).

\hypertarget{a.1-vickreys-mechanical-growth-section-5-figure-2}{%
\subsubsection{A.1 Vickrey's mechanical growth (Section 5, Figure
2)}\label{a.1-vickreys-mechanical-growth-section-5-figure-2}}

A 163-unit invented state with one city and two towns is cut into six
districts within ±8\% of the ideal population. Districts grow from
random seeds by adding the neighbouring unit nearest their centre. The
first attempt strands two units and is discarded. On this map only 3 of
60 random starts finish, and each finished run gives a different plan.

Video: Animation 1 (2 min 02 s).

\hypertarget{a.2-weaver-and-hesss-locationallocation-model-section-6-figure-3}{%
\subsubsection{A.2 Weaver and Hess's location--allocation model (Section
6, Figure
3)}\label{a.2-weaver-and-hesss-locationallocation-model-section-6-figure-3}}

From deliberately poor starting centres, the animation alternates the
transportation-problem assignment, rounding of split units and
re-centring until the assignment stops changing. One iteration produces
a district in two pieces, which the method does not detect. A restart
from different centres converges to a different local optimum.

Video: Animation 2 (2 min 20 s).

\hypertarget{a.3-nagels-local-search-section-7-figure-4}{%
\subsubsection{A.3 Nagel's local search (Section 7, Figure
4)}\label{a.3-nagels-local-search-section-7-figure-4}}

From an inherited map of six equal-area strips (maximum population
deviation 74\%), moves and trades lower a weighted score to a local
optimum within 0.3\% equality. Rerunning from the same start with only
the partisan weight changed gives Party A 2, 3 or 4 of 6 seats on a 51\%
statewide vote.

Video: Animation 3 (2 min 36 s).

\hypertarget{a.4-garfinkel-and-nemhausers-exact-method-section-8-figure-5}{%
\subsubsection{A.4 Garfinkel and Nemhauser's exact method (Section 8,
Figure
5)}\label{a.4-garfinkel-and-nemhausers-exact-method-section-8-figure-5}}

On a 5 × 5 grid, Phase 1 examines 2,799 connected sets of units and
keeps 609 feasible districts. Phase 2 runs a branch-and-bound search for
an exact cover and finds a unique optimal plan with a worst-case
population deviation of 4.13\%. A closing panel shows how the number of
possible partitions grows with problem size.

Video: Animation 4 (1 min 57 s).

\hypertarget{references}{%
\subsection{References}\label{references}}

Links are given for sources consulted directly in preparing this paper.
Works marked ``cited in'' are described here from the secondary sources
named, and their details should be checked against the originals before
citation.

\hypertarget{cases}{%
\subsubsection{Cases}\label{cases}}

\begin{itemize}
\tightlist
\item
  \emph{Colegrove v. Green}, 328 U.S. 549 (1946)
\item
  \emph{Baker v. Carr}, 369 U.S. 186 (1962)
\item
  \emph{Gray v. Sanders}, 372 U.S. 368 (1963)
\item
  \emph{Wesberry v. Sanders}, 376 U.S. 1 (1964)
\item
  \emph{Reynolds v. Sims}, 377 U.S. 533 (1964)
\item
  \emph{Kirkpatrick v. Preisler}, 394 U.S. 526 (1969)
\item
  \emph{Wells v. Rockefeller}, 394 U.S. 542 (1969)
\item
  \emph{Mahan v. Howell}, 410 U.S. 315 (1973)
\item
  \emph{Gaffney v. Cummings}, 412 U.S. 735 (1973)
\item
  \emph{Karcher v. Daggett}, 462 U.S. 725 (1983)
\end{itemize}

\hypertarget{primary-sources-19551983}{%
\subsubsection{Primary sources,
1955--1983}\label{primary-sources-19551983}}

\begin{itemize}
\tightlist
\item
  Bodin, L. D. 1973. ``A Districting Experiment with a Clustering
  Algorithm.'' \emph{Annals of the New York Academy of Sciences} 219.
  Cited in Altman 1997.
\item
  Cooper, L. 1963. ``Location-Allocation Problems.'' \emph{Operations
  Research} 11(3): 331--343.
\item
  Dauer, M. J., and R. G. Kelsay. 1955. ``Unrepresentative States.''
  \emph{National Municipal Review} 44(11).
\item
  de Grazia, A. 1963. \emph{Apportionment and Representative
  Government}. New York: Praeger.
\item
  Dixon, R. G. 1968. \emph{Democratic Representation: Reapportionment in
  Law and Politics}. New York: Oxford University Press.
\item
  Forrest, E. 1964. ``Apportionment by Computer.'' \emph{The American
  Behavioral Scientist} 7(4). Cited in Steingart 2022.
\item
  \href{https://pubsonline.informs.org/doi/fpi/10.1287/mnsc.16.8.B495}{Garfinkel,
  R. S., and G. L. Nemhauser. 1970. ``Optimal Political Districting by
  Implicit Enumeration Techniques.''} \emph{Management Science} 16(8):
  B495--B508.
\item
  Garvin, W. W. 1960. \emph{Introduction to Linear Programming}. New
  York: McGraw-Hill.
\item
  \href{https://zendy.io/title/10.1002/bs.3830140510}{Gearhart, B. C.,
  and J. M. Liittschwager. 1969. ``Legislative Districting by
  Computer.''} \emph{Behavioral Science} 14(5).
\item
  Goff, 1972, quoted in Altman 1997 (Reagan remark on computer
  reapportionment).
\item
  Gudgin, G., and P. J. Taylor. 1979. \emph{Seats, Votes, and the
  Spatial Organisation of Elections}. London: Pion.
\item
  Hakimi, S. L. 1964. ``Optimum Locations of Switching Centers and the
  Absolute Centers and Medians of a Graph.'' \emph{Operations Research}
  12(3): 450--459.
\item
  \href{https://arxiv.org/pdf/2303.05631}{Harris, C. C. 1964. ``A
  Scientific Method of Districting.''} \emph{Behavioral Science} 9(3):
  219--225.
\item
  \href{https://cacm.acm.org/?p=14874}{Helbig, R. E., P. K. Orr, and R.
  R. Roediger. 1972. ``Political Redistricting by Computer.''}
  \emph{Communications of the ACM} 15(8): 735--741.
\item
  \href{https://econpapers.repec.org/RePEc:inm:oropre:v:13:y:1965:i:6:p:998-1006}{Hess,
  S. W., J. B. Weaver, H. J. Siegfeldt, J. N. Whelan, and P. A. Zitlau.
  1965. ``Nonpartisan Political Redistricting by Computer.''}
  \emph{Operations Research} 13(6): 998--1006.
\item
  \href{https://publications.iowa.gov/46148/1/memo_legisl_redsitricting_1981_OCR_.pdf}{Iowa
  Legislative Service Bureau. 1981. Memorandum on legislative
  redistricting.}
\item
  Jenkins, M. A., and J. W. Shepherd. 1972. ``Decentralizing High School
  Administration in Detroit: An Evaluation of Alternative Strategies of
  Political Control.'' \emph{Economic Geography} 48(1). Cited in Altman
  1997 and Becker and Solomon 2020.
\item
  Kaiser, H. F. 1966. ``An Objective Method for Establishing Legislative
  Districts.'' \emph{Midwest Journal of Political Science} 10(2):
  200--213.
\item
  Karp, R. M. 1972. ``Reducibility among Combinatorial Problems.'' In R.
  E. Miller and J. W. Thatcher (eds.), \emph{Complexity of Computer
  Computations}. New York: Plenum.
\item
  Liittschwager, J. M. 1973. ``The Iowa Redistricting System.''
  \emph{Annals of the New York Academy of Sciences} 219.
\item
  Lloyd, S. P. 1982. ``Least Squares Quantization in PCM.'' \emph{IEEE
  Transactions on Information Theory} 28(2): 129--137 (Bell Labs
  memorandum, 1957).
\item
  Mills, G. 1967. ``The Determination of Local Government Electoral
  Boundaries.'' \emph{Operational Research Quarterly} 18(3): 243--255.
\item
  Moshman, J., and G. Kokiko. 1973. Block-trading redistricting
  algorithm. \emph{Annals of the New York Academy of Sciences} 219.
  Cited in Altman 1997.
\item
  \href{https://pubsonline.informs.org/doi/references/10.1287/mnsc.44.8.1100}{Nagel,
  S. S. 1965. ``Simplified Bipartisan Computer Redistricting.''}
  \emph{Stanford Law Review} 17: 863--899.
\item
  Nagel, S. S. 1972. ``Computers and the Law and Politics of
  Redistricting.'' \emph{Polity} 5(1).
\item
  \href{https://www.icpsr.umich.edu/web/ICPSR/studies/7244/staff}{Nagel,
  S. S. Congressional Redistricting Computer Program (ICPSR 7244).}
\item
  Papayanopoulos, L. (ed.). 1973. \emph{Democratic Representation and
  Apportionment: Quantitative Methods, Measures, and Criteria}.
  \emph{Annals of the New York Academy of Sciences} 219.
\item
  Reock, E. C. 1961. ``A Note: Measuring Compactness as a Requirement of
  Legislative Apportionment.'' \emph{Midwest Journal of Political
  Science} 5(1): 70--74.
\item
  Rossiter, D. J., and R. J. Johnston. 1981. ``Program GROUP: The
  Identification of All Possible Solutions to a
  Constituency-Delimitation Problem.'' \emph{Environment and Planning A}
  13. Cited in Becker and Solomon 2020.
\item
  Schwartzberg, J. E. 1966. ``Reapportionment, Gerrymanders, and the
  Notion of Compactness.'' \emph{Minnesota Law Review} 50: 443--452.
\item
  Taylor, P. J. 1973. ``A New Shape Measure for Evaluating Electoral
  District Patterns.'' \emph{American Political Science Review} 67(3):
  947--950.
\item
  \href{https://scilit.com/publications/0314485b51e4b81b5ac64c03196d5f81}{Thoreson,
  J. D., and J. M. Liittschwager. 1967. ``Computers in Behavioral
  Science: Legislative Districting by Computer Simulation.''}
  \emph{Behavioral Science} 12(3): 237--247.
\item
  Tobler, W. R. 1973. ``A Continuous Transformation Useful for
  Districting.'' \emph{Annals of the New York Academy of Sciences} 219.
\item
  \href{https://scilit.com/publications/033e1bb0a034b285b126ca83c8416860}{Vickrey,
  W. 1961. ``On the Prevention of Gerrymandering.''} \emph{Political
  Science Quarterly} 76(1): 105--110.
\item
  \href{https://core.ac.uk/download/215561477.pdf}{Weaver, J. B., and S.
  W. Hess. 1963. ``A Procedure for Nonpartisan Districting: Development
  of Computer Techniques.''} \emph{Yale Law Journal} 73(2): 288--308.
\end{itemize}

\hypertarget{secondary-sources}{%
\subsubsection{Secondary sources}\label{secondary-sources}}

\begin{itemize}
\tightlist
\item
  \href{https://thesis.library.caltech.edu/1871/6/5chapter_5.pdf}{Altman,
  M. 1997. ``The Computational Complexity of Automated Redistricting: Is
  Automation the Answer?''} \emph{Rutgers Computer and Technology Law
  Journal} 23(1): 81--142. Also chapter 5 of Altman, \emph{Districting
  Principles and Democratic Representation}, PhD diss., Caltech, 1998.
\item
  Altman, M., K. Mac Donald, and M. P. McDonald. 2005. ``From Crayons to
  Computers: The Evolution of Computer Use in Redistricting.''
  \emph{Social Science Computer Review} 23(3).
\item
  \href{https://records.sos.state.or.us/ORSOSWebDrawer/Record/7102507/File/document}{Altman,
  M., K. Mac Donald, and M. P. McDonald. 2005. ``Pushbutton
  Gerrymanders? How Computing Has Changed Redistricting.''} In T. E.
  Mann and B. E. Cain (eds.), \emph{Party Lines: Competition,
  Partisanship, and Congressional Redistricting}. Washington, DC:
  Brookings.
\item
  \href{https://arxiv.org/pdf/2011.09504}{Becker, A., and J. Solomon.
  2020. ``Redistricting Algorithms.''} arXiv:2011.09504. Published in
  Duchin and Walch (eds.), \emph{Political Geometry} (2022).
\item
  \href{https://www.brookings.edu/wp-content/uploads/2012/04/crc_Brace.pdf}{Brace,
  K. W. c.~2011. ``Technology and Redistricting: A Personal Perspective
  on the Use of Technology in Redistricting over the Past Thirty
  Years.''} Paper prepared for a Brookings Institution conference.
\item
  Mehrotra, A., E. L. Johnson, and G. L. Nemhauser. 1998. ``An
  Optimization Based Heuristic for Political Districting.''
  \emph{Management Science} 44(8): 1100--1114.
\item
  \href{https://ideas.repec.org/a/spr/annopr/v204y2013i1p271-29910.1007-s10479-012-1267-2.html}{Ricca,
  F., A. Scozzari, and B. Simeone. 2013. ``Political Districting: From
  Classical Models to Recent Approaches.''} \emph{Annals of Operations
  Research} 204: 271--299.
\item
  \href{https://mggg.org/publications/political-geometry/08-Steingart.pdf}{Steingart,
  A. 2022. ``Law, Computing and Redistricting in the 1960s.''} In M.
  Duchin and O. Walch (eds.), \emph{Political Geometry: Rethinking
  Redistricting in the US with Math, Law, and Everything In Between}.
  Cham: Birkhäuser.
\end{itemize}

\hypertarget{recent-work-on-complexity-optimization-and-ensembles}{%
\subsubsection{Recent work on complexity, optimization and
ensembles}\label{recent-work-on-complexity-optimization-and-ensembles}}

\begin{itemize}
\tightlist
\item
  \emph{Allen v. Milligan}, 599 U.S. 1 (2023).
\item
  \href{https://pmc.ncbi.nlm.nih.gov/articles/PMC5358383}{Chikina, M.,
  A. Frieze, and W. Pegden. 2017. ``Assessing Significance in a Markov
  Chain without Mixing.''} \emph{Proceedings of the National Academy of
  Sciences} 114(11): 2860--2864.
\item
  \href{https://dspace.mit.edu/handle/1721.1/143888}{DeFord, D., M.
  Duchin, and J. Solomon. 2021. ``Recombination: A Family of Markov
  Chains for Redistricting.''} \emph{Harvard Data Science Review} 3(1).
\item
  \href{https://mggg.org/gerrybook.html}{Duchin, M., and O. Walch
  (eds.). 2022.} \emph{Political Geometry: Rethinking Redistricting in
  the US with Math, Law, and Everything In Between}. Cham: Birkhäuser.
\item
  \href{https://www.math.cmu.edu/~af1p/Texfiles/COMPLEXPART.pdf}{Dyer,
  M. E., and A. M. Frieze. 1985. ``On the Complexity of Partitioning
  Graphs into Connected Subgraphs.''} \emph{Discrete Applied
  Mathematics} 10(2): 139--153.
\item
  \href{https://scholars.duke.edu/publication/1296485}{Herschlag, G., H.
  S. Kang, J. Luo, C. V. Graves, S. Bangia, R. Ravier, and J. C.
  Mattingly. 2020. ``Quantifying Gerrymandering in North Carolina.''}
  \emph{Statistics and Public Policy} 7(1): 30--38.
\item
  \href{https://imai.fas.harvard.edu/research/smcredist/}{McCartan, C.,
  and K. Imai. 2023. ``Sequential Monte Carlo for Sampling Balanced and
  Compact Redistricting Plans.''} \emph{Annals of Applied Statistics}
  17(4): 3300--3323.
\item
  \href{https://arxiv.org/abs/1908.08881}{Najt, E., D. DeFord, and J.
  Solomon. 2019. ``Complexity and Geometry of Sampling Connected Graph
  Partitions.''} arXiv:1908.08881.
\item
  \href{https://pubsonline.informs.org/doi/10.1287/opre.2021.2141}{Validi,
  H., A. Buchanan, and E. Lykhovyd. 2022. ``Imposing Contiguity
  Constraints in Political Districting Models.''} \emph{Operations
  Research} 70(2): 867--892.
\end{itemize}

\end{document}